\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\newcommand{\papertitle}{Exact finite-distance extremizers for the symmetric decagon centering gap}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{19 November 2026}
\begin{document}
\PaperTitleBlock

\begin{abstract}
We consider the difference between the centered and unrestricted vertex
indices of an origin-symmetric planar decagon at a prescribed linear
Banach--Mazur distance from an affine-regular hexagon. Conditional on the
specified predecessor results, every sufficiently small positive distance
level has a maximizing decagon, unique up to invertible linear maps.
Its vertices and maximal gap form an analytic family. The exact shape
saturates a short-side constraint, the containment cap, the gauge switch
and the centered orientation switch; a further stationarity equation
selects its radius. The proof lifts a limiting quartic loss identity to
twelve finite constraint slacks and obtains one common neighborhood in
which all slacks must vanish. The constructed body's exact distance and
all optimal sandwich maps have a geometric proof independent of the
vertex-index premises, using the quartic source's finite-geometry data.
\end{abstract}
\PaperAssuranceStatus{The results are provisional. Claude provided
adversarial AI review of the complete preceding manuscript. Exact algebra
and finite geometry checks passed at the scopes documented in the
support; these do not certify the continuous or global arguments.
The index conclusions depend on earlier provisional results about actual
enclosing polygons; their full proof chain is not verified here.
The constructed family's metric has a separate internal geometric
argument. Qualified human mathematical examination and formal proof
verification are undocumented. Further verification is needed before
the claims can be treated as established.}

\section{The exact finite-distance problem}\label{sec:intro}

For an origin-symmetric planar convex body \(K\) with interior, its
gauge is
\[
 N_K(p)=\inf\{t>0:p\in tK\}.
\]
The vertex index \(V(K)\) is the infimum of \(\sum_iN_K(p_i)\)
over finite enclosures \(K\subset\conv\{p_i\}\) \cite{bl}.
The centered restriction \(W(K)\) uses origin-centered
parallelograms. In both definitions the cost is the sum of the
gauges of the actual extreme vertices of the enclosure.
We fix
\begin{equation}\label{eq:distance}
 H=\{(x,y):|x|,|y|,|y-x|\le1\},\qquad
 \delta(K)=\inf_{L\in{\rm GL}(2,\R)}
 \{\rho-1:H\subset LK\subset\rho H,\ \rho\ge1\}.
\end{equation}
There are no translations in this convention. The two indices and
\(\delta\) are invariant under invertible linear changes of \(K\).
A genuine symmetric decagon has ten distinct extreme vertices.
For \(h>0\) put
\begin{equation}\label{eq:envelope}
 M_{10}(h)=\sup\{W(K)-V(K):K\text{ is a genuine symmetric decagon},
                              \ \delta(K)=h\}.
\end{equation}

The quartic predecessor \cite{quartic} gives
the conditional expansion
\begin{equation}\label{eq:quartic}
 M_{10}(h)=h^2/4+c_*h^3+d_*h^4+o(h^4),\qquad
 c_*=\frac{36+35\sqrt2}{48},\quad
 d_*=-\frac{35428+26557\sqrt2}{3456},
\end{equation}
and classifies the sequences attaining the displayed coefficients.
That result does not identify a maximizing body at each fixed \(h\).
Its analytic comparison family prescribes a radius only through
second order. The present question is the exact maximization problem
\eqref{eq:envelope}, including attainment and uniqueness.

\begin{theorem}\label{thm:main}
Assume the predecessor inputs stated precisely in
\S\ref{sec:imports}. There is \(h_0>0\) and a family \(K_h^*\),
whose five representative vertices are real-analytic in \(h\)
at zero, such that for every \(0<h<h_0\):
\begin{enumerate}
\item \(K_h^*\) is a genuine symmetric decagon with \(\delta(K_h^*)=h\)
and attains \(M_{10}(h)\).
\item Every genuine symmetric decagon attaining \(M_{10}(h)\) is
an invertible linear image of \(K_h^*\).
\item \(M_{10}(h)\) is the restriction of a real-analytic function
at zero. It is given exactly by
\[
 M_{10}(h)=W_d(h)-F_h(Z_*(h),1),
\]
where \(F_h\) denotes \eqref{eq:F} evaluated at the constructed
body's parameters at \(h\), the coordinate functions are defined in \S\ref{sec:data}
and \(Z_*(h)\) is selected by the contact equations and radius
stationarity in \S\ref{sec:branch}.
\end{enumerate}
\end{theorem}

The analytic continuation in the last assertion is an exact local
description, not a replacement of \(M_{10}\) by a truncated Taylor
polynomial. We obtain no numerical value of \(h_0\) and compute no
new higher-order envelope coefficient. The constructed family also
has an exact metric and sandwich-map classification independent of
the index premises; see Theorem~\ref{thm:metric}.

\paragraph{Strategy and the crux.}
First, a smooth relaxation records seven finite metric tests,
three radial constraints and two centered-value constraints.
At the limiting profile its loss identity has a strictly positive
weight on each of the twelve slacks, while the sole remaining
direction has negative curvature. The crux is to lift this
certificate to one common finite-\(h\) neighborhood, including
formal points on both sides of the radial floor. Every maximizing
tuple in that neighborhood must saturate all twelve constraints,
and a single analytic stationary radius remains. The constructed body
realizes this relaxed maximizer: its actual map is \(M_h\), its radius
is uniquely selected, and its centered loss is zero. Finally, the quartic source's
quartic classification brings every potentially competing sequence
into that neighborhood. This last step covers arbitrary relative
rates and does not assume compactness of the open class of genuine
decagons.

\section{Exact data and conditional inputs}\label{sec:data}

\subsection{What is imported}\label{sec:imports}
The following inputs are taken from the exact Version 1 of the
quartic source \cite{quartic}, dated 18 November 2026. It and the earlier papers
on which its index results depend are the author's own provisional,
unrefereed preprints. Their complete earlier proofs are not
re-established here.

\begin{description}
\item[H1 and H2.]
We retain the quartic source's \S2 premises: the hexagon value
\(V(H)=W(H)=3+2\sqrt2\), its cardinality and triangle facts,
and the complete equality classification used to localize
arbitrary enclosures, including noncentered endpoints and all
symmetry copies. The hexagon value differs from the equality
\(V(H)=6\) asserted in \cite[abstract and Remark 2 after
Theorem 4.1, arXiv v1]{bl}; we use it conditionally, not as
an uncontested standard fact.
\item[P1 and P2.]
We retain the quartic source's quantitative extraction and actual-enclosure
comparisons at the scopes stated in its \S2. In particular,
P2 applies to every nearby actual enclosing quadrilateral,
before minimization, on common collars and for
\(g\ge1-Lh\) for each fixed finite \(L\), including \(g<1\).
Its global localization excludes the remaining orientation,
triangles and genuine enclosures with at least five vertices.
Trial-enclosure feasibility is not a substitute for P2.
\item[Envelope and classification.]
The quartic source's Theorem 1.1 gives the uniform quartic upper bound and a
comparison family in \eqref{eq:quartic}. Its Lemma 3.1,
Theorem 5.2 and the orientation-loss identity in the proof
of that theorem give full-tail actual-distance charts,
the unique limiting profile, and the one-sided finite-switch
condition. These results are used for global extraction.
\item[Optimal-map control.]
The compactness argument of \cite[\S6]{cubicext} first gives,
after a fixed hexagon symmetry on a subsequence, an actual optimal
map \((I+\Delta_h)M_h\) with \(\Delta_h\to0\).
For bounded controls supplied by the quartic source's Lemma 3.1,
the contact-cone argument inside its \emph{proof} of Lemma 3.2
then gives \(\Delta_h=O(h^3)\).
The homogeneous contact cone in that proof contains only zero.
The \(O(h^3)\) assertion is not the statement of that lemma.
\item[Analytic scalar data.]
The quartic source's \S2.1 gives the exact scalar formulas and one fixed
regular neighborhood for their denominators and radical
arguments. Its \S4 (its own equations (16)--(17)) and Lemma 4.1,
give the stationary-radius jets, bounded minimizing scales,
and uniform convergence of the normalized clipped objective
and its minimum. The jets are at the stationary radius
\(Z_e\); their extension to arbitrary radii is proved in
\S\ref{sec:analytic}.
\item[Finite geometry.]
The quartic source's Lemma 6.1 gives the nonsingular three-contact Jacobian.
Its \S6.1 and Appendix A give the exhaustive leading
geometry signs and exact incidences. Its \S6.2 supplies the
fixed-collar branch-curvature argument. We transfer these
coordinate facts to the new analytic branch explicitly,
rather than invoke a metric theorem stated for a different
prescribed-radius family.
\end{description}

These names distinguish the index premises from algebraic and
geometric source facts. The new finite relaxation, uniform
constraint saturation and global uniqueness argument are proved
here. The imported assertions concern their stated neighborhoods;
none supplies the present finite-distance conclusion.

\subsection{Constants and exact charts}\label{sec:charts}
Write
\begin{equation}\label{eq:constants}
\begin{gathered}
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad s_0=2-r,\quad
 \tau=r-1=1/T,\quad B=T/2,\quad \beta_*=r/3,\\
 a_*=(9+8r)/4+G\beta_*/2,\qquad
 b_*=33/4-5r+s_0\beta_*/2,\\
 \Lambda_W=(910+709r)/432,\qquad
 m=1+G\beta_*=(5+2r)/3,\qquad z_1=13/12+5r/6.
\end{gathered}
\end{equation}
An admissible chart has the half-cycle
\(e_1,v,e_2,z_v,w\), followed by its negatives, where
\begin{equation}\label{eq:chart}
\begin{gathered}
 \Gamma=G-ah,\quad U=1-gh,\quad J_w=\Gamma gh,\quad
 w=(-U,J_w),\\
 \sigma=s_0+(b+s_0-\tau\beta)h,\quad
 U_y=1+\beta h-\beta h^2/\sigma,\quad
 d=\frac{\Gamma hU_y}{1+\Gamma\beta h},\\
 M=\begin{pmatrix}1+h&\beta h\\d&U_y\end{pmatrix},\qquad
 v=(A,D)=M^{-1}\binom{1-h^2/(1-d)+\eta h^2}{1+h},\\
 z_v=(z_x,z_y)=M^{-1}\binom{-\sigma}{1+h-\sigma}
                         +\binom0{\zeta h^2}.
\end{gathered}
\end{equation}
Admissibility requires ten genuine ordered vertices and the
\emph{actual} scale \(h=\delta(K)\). The nominal matrix \(M\)
need not be a feasible or optimal sandwich for an arbitrary
admissible chart.

The six rescaled shape controls are
\begin{equation}\label{eq:controls}
 \gamma=\frac{g-1}{h},\quad
 \mu=\frac{\beta-\beta_*}{h},\quad
 \alpha=\frac{a-a_*}{h},\quad
 \chi=\frac{b-b_*}{h},\quad
 \epsilon=\frac{\eta}{h},\quad
 \xi=\frac{\zeta}{h}.
\end{equation}
All subsequent formal neighborhoods are small fixed neighborhoods
of the limiting values in \eqref{eq:profile} below. The raw chart
parameters are therefore in the quartic source's fixed box for small \(h\).
Since \(\gamma\) will be near \(-m\), a fixed \(L>m\),
enlarged once if necessary, ensures \(g\ge1-Lh\).
This checks the inward-amplitude scope required by P1--P2.

\subsection{The exact scalar values}\label{sec:scalar}
For positive \(Q,S\) near \(1,T-1\), the upper star is
\begin{equation}\label{eq:star}
 p(Q,S)=
 \left(\frac{AS((A-D)Q-1)}{AQ+DS-1},
       \frac{DQ(1+(A-D)S)}{AQ+DS-1}\right).
\end{equation}
Set \(\theta=(z_y-1)/z_x\) and
\begin{equation}\label{eq:F}
 F(Z,Q)=Z-\theta\{p_x(Q,Z-Q)+p_x(Z-Q,Q)\}
                 +p_y(Q,Z-Q)+p_y(Z-Q,Q).
\end{equation}
The parameters of the chart are suppressed in this notation.
The cap and the gauge polynomial are
\begin{equation}\label{eq:gauge}
\begin{gathered}
 C_h=\frac{\Gamma}{\Gamma A-D},\qquad k=z_yA-z_xD,\\
 H_g(Z,Q)=kQ[1+(A-D)(Z-Q)]-z_yAZ.
\end{gathered}
\end{equation}
At \(h=0,Z=T,Q=1\), \(\partial_QH_g=1\). Let \(Q_g(Z)\)
be the analytic root near one. Directly clearing the positive
denominator in \eqref{eq:star} gives
\begin{equation}\label{eq:polar}
 H_g(Z,Q)=
 (z_yp_x(Q,Z-Q)-z_xp_y(Q,Z-Q))(AQ+D(Z-Q)-1).
\end{equation}
Thus \(H_g\ge0\) has the same sign as this polar residual
and is locally equivalent to \(Q\ge Q_g(Z)\).

The centered scalar values are independently optimized. Define
\begin{equation}\label{eq:centered}
\begin{gathered}
 c_d=(A+D)/2,\qquad
 x_d=\frac{(A-D)(D-\theta A)}{2c_d},\\
 W_d=\frac{\bigl(\sqrt{1+x_d}
                 +\sqrt{D+\theta A+x_d}\bigr)^2}{c_d},\\
 u_c=A/U,\quad v_c=D+J_wu_c,\quad k_c=v_c-1,\quad
 c_c=(v_c+1)/2,\\
 P_c=1-\frac{k_c^2}{u_c(v_c+1)},\qquad
 R_c=\frac{4v_c}{v_c+1},\qquad
 C=\frac{(\sqrt{P_cu_c}+\sqrt{R_c})^2}{c_c}.
\end{gathered}
\end{equation}
P2 supplies the exact diagonal and global formulas
\begin{equation}\label{eq:global}
\begin{gathered}
 Q^\sharp(Z)=\max\{1,Z-C_h,Q_g(Z)\},\qquad
 V_d=\min_ZF(Z,Q^\sharp(Z)),\\
 V=\min(V_d,C),\qquad W=\min(W_d,C).
\end{gathered}
\end{equation}
The minimum is on P2's fixed localized radial collar.
The competing orientation is exactly centered, with unrestricted
and centered value \(C\). In particular, a positive gap implies
\(V=V_d\). The actual vertices, containment and selected gauges
of the local constructions are part of P2; formal rational
values alone would not identify the indices.

\subsection{The stationary jets and profile}\label{sec:jets}
Let \(Z_e\) be the relaxed stationary radius near \(T\):
\[
 F_Z(Z_e,1)=0,\qquad E_{\rm rel}=F(Z_e,1).
\]
It is analytic because \(F_{ZZ}(T,1)=r>0\) at \(h=0\).
For reference define
\begin{equation}\label{eq:jetconstants}
\begin{gathered}
 K_1=(3+6r)/8,\qquad k_0=(1+6r)/8,\\
 D_0=-571/48-2371r/192,\quad
 C_0=-329/36-10181r/1728,\\
 R_0=-10949/864+20749r/1728,\quad
 L_0=-3167/432-3131r/576,\\
 D_2(\mu)=D_0+K_1(\mu+\Lambda_W),\qquad
 C_2(\mu)=C_0+(s_0/2)(\mu+\Lambda_W),\\
 R_2(\mu)=R_0+(r/2)(\mu+\Lambda_W),\qquad
 L_2(\mu)=L_0+(G/2)(\mu+\Lambda_W).
\end{gathered}
\end{equation}
The analytic scalar input gives, uniformly on bounded formal control sets,
\begin{equation}\label{eq:jets}
\begin{aligned}
 W_d-E_{\rm rel}
 &=h^2/4+c_*h^3+
  [D_2(\mu)-s_0\alpha/8-G\chi/8-s_0\epsilon/8+\xi/4]h^4
  +o(h^4),\\
 Z_e&=T+z_1h+L_2(\mu)h^2+o(h^2),\\
 (Z_e-C_h-1)/h^2&=C_2(\mu)-\alpha/T^2+o(1),\\
 (Q_g(Z_e)-1)/h^2&=R_2(\mu)-T\chi+o(1).
\end{aligned}
\end{equation}
Also \(F_Q(Z_e,1)=Th^2+O(h^3)\). The expansion of the
finite centered switch gives
\begin{equation}\label{eq:orientjet}
 C-W_d=-3B(\mu+\Lambda_W+r\gamma/3)h^2+o(h^2).
\end{equation}
Equations \eqref{eq:jets}--\eqref{eq:orientjet} are coefficient
identities for the explicit analytic functions
\eqref{eq:star}--\eqref{eq:centered}; they hold at every bounded formal
control, admissible or not. This scope is recorded in the quartic
source's \S4 and Appendix B, with analytic continuation in the controls
explained in \cite[\S4]{cubicext}.
These are stationary-radius assertions. They will not be used
as arbitrary-radius assertions without the bridge in
Lemma~\ref{lem:analytic}.

The quartic source's quartic equality profile is
\begin{equation}\label{eq:profile}
\begin{gathered}
 \gamma_*=-m,\qquad
 \mu_*=-\Lambda_W+rm/3=-(718+469r)/432,\\
 \alpha_*=-22025/432-20693r/576,\qquad
 \chi_*=5411/144-43367r/1728,\qquad
 \epsilon_*=\xi_*=0,\\
 x_*=-1/(2r),\qquad
 t_0=L_2(\mu_*)+x_*=-2735/432-2827r/576.
\end{gathered}
\end{equation}
The last variable is a radius coefficient, not the map entry
\(t_m\) introduced next.

\section{Twelve finite constraints on thirteen variables}
\label{sec:relaxation}

Use the thirteen variables
\begin{equation}\label{eq:X}
 X=(\gamma,\mu,\alpha,\chi,\epsilon,\xi,
                          x_m,y_m,q_m,t_m,t,q,\ell).
\end{equation}
The first six determine the raw parameters through
\eqref{eq:controls}. For the remaining variables put
\begin{equation}\label{eq:relative}
 Z=T+z_1h+th^2,\qquad Q=1+qh^2,\qquad
 D_m=\begin{pmatrix}x_m&y_m\\q_m&t_m\end{pmatrix},
 \qquad R=I+h^3D_m.
\end{equation}
The symbols \(q,t\) concern the scalar radius; \(q_m,t_m\)
are entries of a relative sandwich map.
Write
\[
 \begin{gathered}
 E_1=Me_1,\quad E_2=Me_2,\quad C_v=Mv,\quad J_z=Mz_v,\\
 V_s=E_1+\Gamma E_2,\qquad E_w=-Mw=E_1-ghV_s.
 \end{gathered}
\]
For two planar vectors write \([u,v]=\det(u,v)\).

The seven selected metric slacks are
\begin{equation}\label{eq:metric-slacks}
\begin{aligned}
 c_1&=\bigl(1+h-(RE_1)_x\bigr)/h^3,\\
 c_2&=\bigl(1+h-(RC_v)_y\bigr)/h^3,\\
 c_3&=\bigl(1+h-(RJ_z)_y+(RJ_z)_x\bigr)/h^3,\\
 c_4&=[RV_s,e_1-RE_1]/h^3,\\
 c_5&=[R(C_v-E_1),(1,1)-RE_1]/h^3,\\
 c_6&=[R(J_z-E_2),e_2-RE_2]/(s_0h^3),\\
 c_7&=[R(E_w+J_z),e_1+RJ_z]/h^2.
\end{aligned}
\end{equation}
For a true distance-\(h\) body and an actual optimal map \(RM\),
these are nonnegative. The first three are strip tests.
The others are directed supporting-side tests on hexagon vertices.
In \(c_4\), the original short-side test has first been divided
by the exact positive factor \(gh\):
\begin{equation}\label{eq:shortidentity}
 [R(E_1-E_w),e_1-RE_w]=gh[RV_s,e_1-RE_1].
\end{equation}
This division is essential for controlling arbitrary map-displacement
rates. The side tested by \(c_7\) is the second side meeting the
split vertex.

The five remaining slacks are
\begin{equation}\label{eq:scalar-slacks}
\begin{gathered}
 c_8=q,\qquad c_9=(Q-Z+C_h)/h^2,\qquad c_{10}=H_g(Z,Q)/h^2,\\
 c_{11}=(C-W_d)/h^2+\ell h^2,\qquad c_{12}=\ell.
\end{gathered}
\end{equation}
For an actual body choose a minimizing radius in
\eqref{eq:global} and set
\begin{equation}\label{eq:loss-variable}
 \ell=(W_d-W)/h^4.
\end{equation}
Then all five slacks are nonnegative. In particular \(c_{11}\)
and \(c_{12}\) encode \(W\le C\) and \(W\le W_d\), without
differentiating their minimum at an orientation tie.

Define
\begin{equation}\label{eq:objective}
 f(h,X)=
 \frac{W_d-F(Z,Q)-h^2/4-c_*h^3}{h^4}-\ell.
\end{equation}
For the actual tuple of a body with positive gap, this equals
\((W-V-h^2/4-c_*h^3)/h^4\).
The optimization direction matters: \(V_d\) is a minimum, so
subtracting its actual minimizing value is represented by
maximizing \(W_d-F\) over the permitted radial tuples.
Allowing a larger \(\ell\) can only lower the objective.
We retain only necessary geometric inequalities; not every formal
feasible point must represent a body of exact distance \(h\).
Thus the finite problem is an upper relaxation, not a new
parametrization theorem for all formal controls.

\subsection{Analytic extension on an open set}\label{sec:analytic}

\begin{lemma}\label{lem:analytic}
The objective \eqref{eq:objective} and all twelve slacks
extend jointly real-analytically to a neighborhood of
\((h,X)=(0,X_0)\), where
\[
 X_0=(\gamma_*,\mu_*,\alpha_*,\chi_*,0,0,0,0,0,0,t_0,0,0).
\]
The neighborhood is open in the formal variables, including
\(q<0\).
\end{lemma}
\begin{proof}
The exact chart and scalar formulas have regular denominators
and radical arguments by the analytic scalar input. It remains to justify each
division by a power of \(h\); feasibility is not used.

For \(c_1,c_2,c_3\), use the exact nominal contacts
\[
 (E_1)_x=1+h,\quad (C_v)_y=1+h,\quad
 (J_z)_y-(J_z)_x=1+h+\xi h^3(U_y-\beta h).
\]
The identity \([V_s,e_1-E_1]=0\), which follows from the
formula for \(d\), gives the exact expression
\begin{equation}\label{eq:c4analytic}
 c_4=[D_mV_s,e_1-E_1]-[V_s,D_mE_1]
                         -h^3[D_mV_s,D_mE_1].
\end{equation}
The nominal determinants for \(c_5\) and \(c_6\) are
\((1-d)\epsilon h^3\) and \(\beta\xi h^4\), respectively.
Expanding their two-by-two determinants in \(h^3D_m\)
therefore cancels the stated powers exactly.

For the second split-side test, put \(f_s=1+\Gamma\beta\).
Its nominal quotient is
\begin{equation}\label{eq:c7analytic}
 \frac{[E_w+J_z,e_1+J_z]}{h^2}
 =-\frac{\gamma+f_s+\gamma f_sh}{1+f_sh}[V_s,e_1+J_z].
\end{equation}
The relative-map corrections are
\[
 h\{[D_m(E_w+J_z),e_1+J_z]+[E_w+J_z,D_mJ_z]\}
       +h^4[D_m(E_w+J_z),D_mJ_z].
\]
All coefficients are analytic. No assumption \(g\ge g_{\min}\)
was inserted in this calculation.

\emph{The arbitrary-radius bridge.}
The stationary jets \eqref{eq:jets} concern \(Z_e\).
To pass to arbitrary \(Z,Q\), first obtain an estimate on
an open \(Q\)-collar, including values below one. The exact
product form of \eqref{eq:F}, with \(\Pi=Q(Z-Q)\), is
\begin{equation}\label{eq:product}
 F=Z+\frac{\mathcal N_0+\mathcal N_1\Pi}
              {\mathcal B_0+\mathcal B_1\Pi},
\end{equation}
where
\begin{equation}\label{eq:product-data}
\begin{aligned}
 \mathcal N_0&=Z^2(\theta A^2+D^2)-Z(\theta A+D),\\
 \mathcal N_1&=(A+D)Z(A-D)(D-\theta A),\\
 \mathcal B_0&=ADZ^2-(A+D)Z+1,\qquad
 \mathcal B_1=(A-D)^2.
\end{aligned}
\end{equation}
For every formal rescaled control, \(A(0)=D(0)=\theta(0)=1\).
Hence \(A-D\) and \(D-\theta A\) are \(h\) times analytic
functions. Both \(\mathcal N_1\) and \(\mathcal B_1\) are
therefore divisible by \(h^2\). Differentiation gives
\begin{equation}\label{eq:openQ}
 F_Q=(Z-2Q)
 \frac{\mathcal N_1\mathcal B_0-\mathcal N_0\mathcal B_1}
      {(\mathcal B_0+\mathcal B_1\Pi)^2}.
\end{equation}
The denominator tends to \((Z-1)^4>0\).
Thus \(F_Q=h^2\) times a jointly analytic function on a fixed
open neighborhood of \((Z,Q)=(T,1)\). This proves
\(F_Q=O(h^2)\), with its local derivative bounds, even when
\(Q<1\); it does not assume an extension of a feasibility-restricted
estimate.

The implicit equation for \(Z_e\) is jointly analytic, and its
\(Z\)-derivative at the base point is \(r>0\). Therefore
\(Z_e\) is jointly analytic in the formal controls. Put
\(x=t-L_2(\mu)\). By \eqref{eq:jets},
\[
 Z-Z_e=xh^2+o(h^2).
\]
Use the exact decomposition
\begin{equation}\label{eq:decomposition}
 W_d-F(Z,Q)=(W_d-E_{\rm rel})
       -[F(Z,1)-F(Z_e,1)]-[F(Z,Q)-F(Z,1)].
\end{equation}
Stationarity and \(F_{ZZ}\to r\) give
\[
 F(Z,1)-F(Z_e,1)=(r/2)x^2h^4+o(h^4).
\]
The quartic source's identity \(F_Q(Z_e,1)=Th^2+O(h^3)\) and
\eqref{eq:openQ} give, by integration between \(1\) and
\(1+qh^2\) for either sign of \(q\),
\[
 F(Z,Q)-F(Z,1)=Tqh^4+o(h^4).
\]
The analytic numerator
\[
 \Psi=W_d-F(Z,Q)-h^2/4-c_*h^3
\]
is consequently \(O(h^4)\) for every fixed formal \(X\),
uniformly on smaller compact neighborhoods. Its first four
Taylor coefficients in \(h\) vanish at every \(X\) in an
open set. The joint analytic series thus factors as
\(\Psi=h^4\widetilde\Psi\). This proves the extension of
\(f=\widetilde\Psi-\ell\), for arbitrary bounded \(t,q\)
with \(z_1\) fixed.

For \(c_9\), write
\[
 Q-Z+C_h=(Q-1)-(Z-Z_e)-(Z_e-C_h-1).
\]
The stationary jets make each term analytically \(O(h^2)\).
For \(c_{10}\), the analytic implicit root has
\(\partial_ZQ_g\to\tau\); hence
\[
 Q_g(Z)-1=[R_2(\mu)-T\chi+\tau x]h^2+o(h^2).
\]
Factor \(H_g(Z,Q)\) as \(Q-Q_g(Z)\) times the analytic
integral of \(H_{g,Q}\) along the intervening segment.
This factor tends to one, proving analytic divisibility by
\(h^2\). Finally \eqref{eq:orientjet} and joint analyticity
give the same divisibility for \(C-W_d\), and the added
\(\ell h^2\) in \(c_{11}\) is polynomial. The rows \(c_8,c_{12}\)
need no division. All these arguments hold on one open
formal neighborhood, not only on sampled or feasible paths.
\end{proof}

\section{The strict certificate and uniform saturation}\label{sec:saturation}

\subsection{The limiting problem}\label{sec:certificate}
Put \(x=t-L_2(\mu)\). The limits of the twelve slacks,
in their fixed order, are
\begin{equation}\label{eq:limiting-slacks}
\begin{aligned}
 c_1^0&=-x_m,& c_2^0&=-q_m-t_m,\\
 c_3^0&=-s_0(x_m-q_m)-\tau(t_m-y_m)-\xi,&
 c_4^0&=Gx_m-q_m,\\
 c_5^0&=x_m+y_m+\epsilon,&c_6^0&=t_m-y_m,\\
 c_7^0&=\gamma+m,&c_8^0&=q,\\
 c_9^0&=q-C_2(\mu)-x+\alpha/T^2,&
 c_{10}^0&=q-R_2(\mu)-\tau x+T\chi,\\
 c_{11}^0&=-3B(\mu+\Lambda_W+r\gamma/3),&
 c_{12}^0&=\ell.
\end{aligned}
\end{equation}
In particular, \eqref{eq:c7analytic} has limit
\(\gamma+m\), since
\([V_s,e_1+J_z]\to[(1,G),(\tau,\tau)]=-1\).
The extended objective is
\begin{equation}\label{eq:f0}
 f_0=D_2(\mu)-s_0\alpha/8-G\chi/8-s_0\epsilon/8+\xi/4
                                      -rx^2/2-Tq-\ell.
\end{equation}

\begin{proposition}[Strict limiting certificate]\label{prop:certificate}
On the entire thirteen-dimensional space,
\begin{equation}\label{eq:certificate}
 d_*-f_0=\sum_{i=1}^{12}\lambda_i c_i^0
                         +\frac r2\left(x+\frac1{2r}\right)^2,
\end{equation}
where all weights are strictly positive:
\begin{equation}\label{eq:weights}
 \lambda=\left(
 \frac r8,\frac{s_0}8,\frac14,\frac{s_0}8,\frac{s_0}8,\frac r8,
 \frac{k_0r}3,\frac{3T}4,\frac G8,\frac r8,\frac{k_0}{3B},1
 \right).
\end{equation}
At \(X_0\) every \(c_i^0\) vanishes. Their Jacobian has
rank twelve; its minor deleting the \(t\)-column is \(3/2\).
On the one-dimensional active tangent, normalized by \(dt=1\),
the only other nonzero components are
\[
 d\alpha=T^2,\qquad d\chi=\tau/T=3-2r.
\]
The Lagrangian curvature on that tangent is \(-r\).
\end{proposition}
\begin{proof}
Insert \eqref{eq:jetconstants} into \eqref{eq:f0}
and expand \eqref{eq:certificate}. Using
\(s_0T^2=G\), \(G/T=r\) and \(G/T^2=s_0\)
gives the identity. It is the quartic source's quartic loss identity with
both metric losses resolved into the six finite-contact
rows, and with the additional centered loss \(\ell\).
Strict positivity follows from \(r,T,G,s_0,k_0,B>0\).

For a direct rank check, the first six zero rows in
\eqref{eq:limiting-slacks} successively force
\(x_m=q_m=t_m=y_m=\epsilon=\xi=0\).
The seventh and eleventh fix \(\gamma,\mu\), while the
eighth and twelfth fix \(q,\ell\). The cap and gauge rows
then fix \(\alpha,\chi\) once \(t\) is given.
Their coefficients give the stated minor and tangent.
On the active line \(x-x_*=t-t_0\), so
\eqref{eq:certificate} reduces to
\(f_0=d_*-(r/2)(t-t_0)^2\).
The constraints there are affine; hence the same second
derivative is the Lagrangian curvature.
\end{proof}

\subsection{One common neighborhood}\label{sec:uniform}

\begin{lemma}[Uniform finite saturation]\label{lem:saturation}
There are \(h_0>0\), a fixed neighborhood \(N\) of \(X_0\)
and an analytic tuple \(X_*(h)\) such that, whenever
\(0<h<h_0\), \(X\in N\) and all \(c_i(h,X)\ge0\),
\[
 f(h,X)\le f(h,X_*(h)).
\]
Equality holds only at \(X=X_*(h)\), and every slack
vanishes at \(X_*(h)\).
\end{lemma}
\begin{proof}
\emph{The joint parameter step.}
Let \(c=(c_1,\ldots,c_{12})\) and consider
\[
 \Phi(h,X)=(h,c(h,X),t(X)).
\]
Its derivative at \((0,X_0)\) is block triangular with
determinant \(3/2\). The analytic inverse function theorem,
applied jointly to \(h\) and \(X\), gives
\(X=\mathcal X(h,s,t)\). Choose a fixed product box
\begin{equation}\label{eq:product-box}
 (-h_0,h_0)\times(-\delta,\delta)^{12}
                    \times(t_0-\delta,t_0+\delta)
\end{equation}
inside its domain. A smaller target box and continuity
also give one neighborhood \(N\) of \(X_0\) which maps
into that box for every sufficiently small \(|h|\).
We do not assume that its inverse images are identical
Cartesian boxes in \(X\).

Write \(\widetilde f(h,s,t)=f(h,\mathcal X(h,s,t))\).
At \((0,0,t_0)\), \eqref{eq:certificate} gives
\[
 \partial_{s_i}\widetilde f=-\lambda_i<0.
\]
On one smaller product box these derivatives are all
at most \(-\kappa_s<0\), uniformly in \(h\).
On \(s=0\) the limiting objective is
\[
 \widetilde f(0,0,t)=d_*-\frac r2(t-t_0)^2.
\]
Thus \(\partial_t^2\widetilde f(h,0,t)\le-\kappa_t<0\)
on a fixed smaller interval. The implicit function
theorem gives a unique analytic stationary point
\(t=t(h)\), with \(t(0)=t_0\). Strict concavity makes
it the unique maximum on that interval.
After these reductions, shrink \(h_0\) and \(N\) again
so every \(X\in N\) maps into the final box.

For a feasible point, \(s_i\ge0\). The segment from \(s\)
to zero at fixed \((h,t)\) stays in the product box, so
\[
 \widetilde f(h,0,t)-\widetilde f(h,s,t)
                          \ge\kappa_s\sum_i s_i.
\]
Concavity gives in turn
\[
 \widetilde f(h,0,t(h))-\widetilde f(h,0,t)
                          \ge\frac{\kappa_t}{2}|t-t(h)|^2.
\]
These inequalities prove the assertion with
\(X_*(h)=\mathcal X(h,0,t(h))\).
The fixed neighborhood in rescaled variables is essential;
pointwise strict local maxima with unrelated neighborhoods
would not prove the later global result.
\end{proof}

\section{The exact contact branch and its metric}\label{sec:branch}

\subsection{Equations selecting the radius}\label{sec:radius-branch}
The first six active metric equations have independent
derivatives in \((x_m,y_m,q_m,t_m,\epsilon,\xi)\).
Their exact solution is \(R=I,\eta=\zeta=0\), for every
nearby value of the other controls: those values satisfy
the nominal six incidences identically, and the joint
inverse theorem gives local uniqueness.
For them, \eqref{eq:c7analytic} and transversality give
\begin{equation}\label{eq:gmin}
 g=g_{\min}=\frac1{1+(1+\Gamma\beta)h}.
\end{equation}
Indeed
\[
 e_1=E_1-g_{\min}hV_s,\qquad
 [E_w+J_z,e_1+J_z]=(g_{\min}-g)h[V_s,e_1+J_z],
\]
and the last bracket tends to \(-1\).
The remaining active rows force \(q=\ell=0\) and
\begin{equation}\label{eq:contacts}
 Z-1-C_h=0,\qquad H_g(Z,1)=0,\qquad C-W_d=0.
\end{equation}
Thus every optimizer in the common neighborhood lies
on the exact short-side, cap, gauge and centered-tie contacts.

Here is an equivalent construction without optimization notation.
For \(t\) near \(t_0\), put \(Z=T+z_1h+th^2\), set
\(\eta=\zeta=0\), and impose \eqref{eq:gmin}.
Solve \eqref{eq:contacts} for \(a,b,\beta\).
For the Jacobian use the equivalent second residual
\(Q_g(Z)-1\), not \(H_g(Z,1)\); their signs differ at
the simple root. Since \(t\) enters \(Z\) only through
\(th^2\), it changes the residuals divided by \(h\)
only at order \(h\). Their limiting Jacobian is
therefore the same as in the quartic source:
\begin{equation}\label{eq:contact-jacobian}
 \begin{pmatrix}
 -T^{-2}&0&-r\\
 0&-T&0\\
 0&0&-3B
 \end{pmatrix},\qquad \det=-3/2.
\end{equation}
It has analytic solutions \(a(h,t),b(h,t),\beta(h,t)\).
Define on this branch
\begin{equation}\label{eq:J}
 \mathcal J(h,t)=
 \frac{W_d-F(T+z_1h+th^2,1)-h^2/4-c_*h^3}{h^4}.
\end{equation}
Lemma~\ref{lem:analytic} extends \(\mathcal J\) analytically,
and Proposition~\ref{prop:certificate} gives
\[
 \mathcal J(0,t)=d_*-\frac r2(t-t_0)^2.
\]
The exact optimizing radius is therefore specified by
\begin{equation}\label{eq:stationarity}
 \partial_t\mathcal J(h,t(h))=0,\qquad
 Z_*(h)=T+z_1h+t(h)h^2,\qquad t(0)=t_0.
\end{equation}
Its uniqueness and analyticity follow from
\(\mathcal J_{tt}(0,t_0)=-r\).
Together \eqref{eq:gmin}, \eqref{eq:contacts} and
\eqref{eq:stationarity} describe the exact candidate,
with \(t(h)=t_0+O(h)\). Fixing \(t=t_0\) would prescribe
the radius only through second order.

\subsection{Complete geometry and exact contacts}\label{sec:geometry}
At the stationary branch the rescaled controls tend to
\eqref{eq:profile}. Its image half-cycle is
\[
 (E_1,C_v,E_2,J_z,-e_1).
\]
The last point is exact: \eqref{eq:gmin} gives \(Mw=-e_1\).
The three outer contacts are
\[
 (E_1)_x=1+h,\qquad (C_v)_y=1+h,\qquad
 (J_z)_y-(J_z)_x=1+h.
\]
The lines \(E_1C_v\) and \(E_2J_z\) contain \((1,1)\)
and \(e_2\), with the respective weights of \(E_1\)
and \(J_z\)
\[
 \frac{h}{1+h-d},\qquad
 \frac{\beta h}{\sigma+\beta h}.
\]
They lie strictly between zero and one for small \(h>0\).
The two sides meeting \(-e_1\), and their opposite sides,
supply the other exact inner incidences.

For clarity, the complete finite sign transfer is as follows.
With \(s_1=b_*+s_0-\tau\beta_*\), the first-order image data are
\begin{equation}\label{eq:image-jets}
\begin{gathered}
 E_1=(1+h,Gh)+O(h^2),\quad C_v=(1,1+h)+O(h^2),\\
 E_2=(\beta_*h,1+\beta_*h)+O(h^2),\\
 J_z=(-s_0-s_1h,\tau+(1-s_1)h)+O(h^2),\quad Mw=(-1,0).
\end{gathered}
\end{equation}
These depend only on the zeroth-order raw parameters,
not on the moving first rescaled jets. Hence the quartic source's complete
leading-sign list in \S6.1 and Appendix A transfers unchanged.
\begin{center}
\begin{tabular}{@{}lrrr@{}}\toprule
Tests & Positive constant & Positive \(h\)-term & Exact contact\\\midrule
Ten turns &4&6&0\\
Ten radial determinants &8&2&0\\
Thirty outer-strip tests &21&6&3\\
Sixty inner-side tests &32&20&8\\\bottomrule
\end{tabular}
\end{center}
The indexing makes this a finite exhaustive list, not a
sample of geometry tests. Index the image vertices \(P_i\)
by the displayed half-cycle and its negatives, and the
hexagon vertices by
\(H_j=e_1,(1,1),e_2,-e_1,(-1,-1),-e_2\), starting at zero.
The tests are
\[
 [P_i-P_{i-1},P_{i+1}-P_i],\quad [P_i,P_{i+1}],\quad
 1+h\mp\varphi(P_i),\quad [P_{i+1}-P_i,H_j-P_i],
\]
with \(\varphi=x,y,y-x\), \(i<5\) for the strip tests, and
all ten \(i\), six \(j\) for the last tests.
The exact zero strip rows are \((i,\varphi)=(0,x),(1,y),(3,y-x)\),
each with residual \(1+h-\varphi(P_i)\).
The exact zero inner rows are
\[
 (0,1),(2,2),(3,3),(4,3),(5,4),(7,5),(8,0),(9,0).
\]
They vanish identically for every nearby \(a,b,\beta\)
with \(\eta=\zeta=0\), \(g=g_{\min}\).
The other 99 rows have the positive constant or positive
linear coefficient listed in the quartic source, obtainable by expanding
\eqref{eq:image-jets} in \(\mathbb Q(\sqrt2)\); the full
row data are retained in the support.
Analyticity gives one common small positive interval for
all these finitely many strict signs. Thus the body is a
genuine decagon and
\begin{equation}\label{eq:sandwich}
 H\subset MK_h^*\subset(1+h)H.
\end{equation}

\begin{theorem}[Exact metric and all maps]\label{thm:metric}
For the analytic family defined by
\eqref{eq:gmin}--\eqref{eq:stationarity}, on a sufficiently
small positive interval,
\[
 \delta(K_h^*)=h,\qquad
 \{L:H\subset LK_h^*\subset(1+h)H\}
                         =\{SM_h:SH=H\}.
\]
This geometric assertion does not use H1, H2, P1, P2 or
the global index interpretations of the scalar formulas.
\end{theorem}
\begin{proof}
The analytic construction interprets \(W_d,C,F\) as their
explicit coordinate functions; it requires no index
minimization result. The geometry above gives a feasible
sandwich. For a fixed body, inscribed and circumscribed
Euclidean disks bound both a bounded-factor sandwich map
and its inverse. Such maps form a compact family, so the
distance infimum is attained.

Suppose improving or distinct same-factor maps exist along
\(h_j\downarrow0\). Since \(K_{h_j}^*\to H\), map compactness
allows a subsequence and one fixed symmetry of \(H\) after
which the relative maps are \(I+\Delta_j\), with
\(\Delta_j\to0\).
Subtract the six exact finite contacts before dividing by
\(\|\Delta_j\|\). For the short side remove the exact
positive \(gh\) factor first, using \eqref{eq:shortidentity}.
The resulting coefficients are regular and the errors are
uniformly quadratic in \(\Delta_j\).
If \(\Delta_j\ne0\), a subsequence of normalized displacements
has a unit limit
\(\left(\begin{smallmatrix}x_m&y_m\\q_m&t_m\end{smallmatrix}\right)\)
satisfying
\begin{equation}\label{eq:zero-cone}
\begin{gathered}
 x_m\le0,\qquad q_m+t_m\le0,\qquad
 s_0(x_m-q_m)+\tau(t_m-y_m)\le0,\\
 q_m\le Gx_m,\qquad x_m+y_m\ge0,\qquad t_m-y_m\ge0.
\end{gathered}
\end{equation}
But the first and fourth inequalities give \(x_m-q_m\ge0\).
The third and sixth force \(x_m=q_m\), \(t_m=y_m\).
The first and fourth then force \(x_m=q_m=0\),
and the remaining inequalities force \(y_m=t_m=0\),
contradicting the unit normalization.
No comparison between the rates of \(h_j\) and \(\Delta_j\)
has been used.

Consequently every factor-\((1+h)\) map is \(SM_h\)
for small \(h\). Its exact outer contact excludes a
smaller factor, and compactness also excludes a smaller
unattained infimum. Conversely each such symmetry copy
is feasible and optimal by \eqref{eq:sandwich}.
\end{proof}

\section{Actual minima and the global extremal theorem}\label{sec:global}

\subsection{The clipped minimum on one fixed collar}\label{sec:kink}
Theorem~\ref{thm:metric} establishes \(h=\delta(K_h^*)\)
before P2 is applied. The family also satisfies its
amplitude domain, since \(g=1-mh+O(h^2)\).
At its selected radius,
\begin{equation}\label{eq:triple-tie}
 1=Z_*-C_h=Q_g(Z_*).
\end{equation}
The analytic gauge equation gives
\(Q_g(Z)=\tau Z\) at \(h=0\). Choose one fixed short
collar around \(T\), inside P2's original collar, so that
\(0<Q_{g,Z}<1\) throughout it for all small \(h\).
The cap slope is exactly one. On the entire left part
of this collar, both the cap and the gauge root are
below one. On the entire right part the cap exceeds
both one and the gauge root. Thus the clipped objective
has exactly the two branches
\[
 F(Z,1)\quad(Z\le Z_*),\qquad
 F(Z,Z-C_h)\quad(Z\ge Z_*).
\]
There is no intervening omitted gauge interval.

Both branch second derivatives converge uniformly on this
fixed collar to
\[
 F_0''(Z)=\frac4{(Z-1)^3}>0,\qquad
 F_0(Z)=Z+\frac{2Z}{Z-1}.
\]
This is the quartic source's fixed-collar curvature argument
\cite[\S6.2]{quartic}, applied to the same limiting raw
parameters. At the junction, \eqref{eq:profile} and
\eqref{eq:jets} give the left and right derivatives,
after division by \(h^2\), tending to
\(-1/2\) and \(T-1/2\), respectively.
Positive curvature therefore makes the left branch
strictly decreasing up to the junction and the right
branch strictly increasing after it. The junction is
the unique minimum on the whole fixed short collar.

Shortening the collar does not automatically exclude
an intervening annulus. The quartic source's Lemma 4.1 bounds
\emph{every} localized minimizing radius by
\(Z=Z_e+O(h^2)\); since \(Z_e\to T\), all such minima
eventually lie in the chosen short collar.
P2 excludes the region outside its original collar
and supplies the lower comparison for every nonradial
actual enclosure. It follows that
\[
 V_d=F(Z_*,1).
\]
The exact tie \(C=W_d\) and the positive leading
diagonal gap give
\begin{equation}\label{eq:actual-values}
 V(K_h^*)=F(Z_*(h),1),\qquad W(K_h^*)=W_d=C.
\end{equation}
The analytic radius equation now gives an analytic actual
gap with
\begin{equation}\label{eq:constructed-gap}
 W(K_h^*)-V(K_h^*)=h^2/4+c_*h^3+d_*h^4+O(h^5).
\end{equation}
This formula is used to extract competing sequences,
not to replace their exact finite comparison.

\subsection{All competing sequences}\label{sec:extraction}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose the global upper bound or body uniqueness fails
for arbitrarily small \(h\). Choose \(h_j\downarrow0\)
and genuine decagons whose gaps are at least the
constructed values. Pass to a subsequence on which
either every inequality is strict, or every gap is
equal and every body lies outside the constructed
linear-equivalence class.
By \eqref{eq:constructed-gap} and the envelope and classification input, their normalized
quartic gaps converge to \(d_*\).

The quartic source's Lemma 3.1 and Theorem 5.2 give suitable
actual-distance charts on a full tail, with bounded
controls converging to \eqref{eq:profile}. This is
existence of a chart selection, not a claim about
every arbitrary normalization. The orientation-loss
identity in the quartic source's proof of Theorem 5.2 and its one-sided
\(o(h^3)\) switch condition give
\[
 \ell_j=(W_d-W)/h_j^4\longrightarrow0.
\]

Choose actual optimal sandwich maps. The optimal-map input permits
a subsequence with one fixed hexagon symmetry removed,
relative maps \(I+\Delta_j\), and first
\(\Delta_j\to0\) by \cite[\S6]{cubicext}; the quartic source's
proof of Lemma 3.2 then gives \(\Delta_j=O(h_j^3)\).
The matrices
\(D_j=\Delta_j/h_j^3\) are bounded.
Every convergent subsequence satisfies the limiting
six contact inequalities with \(\epsilon=\xi=0\)
and outer-factor correction zero. That is exactly
the zero-only cone \eqref{eq:zero-cone}.
Hence \(D_j\to0\): otherwise a subsequence of norms
bounded away from zero would have a nonzero
convergent further subsequence. This handles arbitrary
relative rates and oscillations.

Choose any minimizing radius for the localized clipped
scalar problem. The quartic source's Lemma 4.1 gives common bounds for
\[
 x_j=\frac{Z_j-Z_{e,j}}{h_j^2},\qquad
 q_j=\frac{Q^\sharp(Z_j)-1}{h_j^2}.
\]
Convergence of minimum values alone is insufficient.
The proof of that lemma gives uniform convergence of
the normalized clipped objectives on a compact interval
containing all \(x_j\) and \(x_*=-1/(2r)\), to
\begin{equation}\label{eq:limiting-clamp}
 \psi_*(x)=rx^2/2+
              T\max\{0,x-x_*,\tau(x-x_*)\}.
\end{equation}
Its unique minimizer is \(x_*\). Indeed its left
derivative there is \(-1/2\), its right derivative
is \(T-1/2>0\), and each side is strictly convex.
If some choice of \(x_j\) did not converge to \(x_*\),
pass to a subsequence bounded away from \(x_*\),
then to one converging to \(\bar x\).
Minimality and uniform convergence imply
\(\psi_*(\bar x)\le\psi_*(x_*)\), contradicting
uniqueness. Thus every choice of localized minimizer
has \(x_j\to x_*\).
Uniform convergence of the three threshold functions
then gives \(q_j\to0\), and \eqref{eq:jets} gives
\[
 t_j=\frac{Z_j-T-z_1h_j}{h_j^2}
         =x_j+L_2(\mu_j)+o(1)\longrightarrow t_0.
\]

All thirteen variables now converge to \(X_0\) on
the retained subsequence. The gaps are eventually
positive, so \eqref{eq:global} gives \(V=V_d\).
The actual optimal map, minimizing radius and
\(\ell_j\) produce a tuple satisfying every finite
inequality, and \eqref{eq:objective} is exactly
the normalized actual gap.
For large \(j\), that tuple lies in the one fixed
neighborhood of Lemma~\ref{lem:saturation}. The lemma
gives its gap no larger than the constructed gap,
with equality only at \(X_*(h_j)\).
This excludes strict improvement. In the equality
case all explicit chart coordinates coincide, so
the bodies are linearly equivalent, again a
contradiction.

The explicit genuine family supplies attainment.
No compactness theorem for the nonclosed class of
genuine decagons was used.
Finally, \eqref{eq:actual-values} and the analytic
construction show that its exact envelope is
analytic. This proves all assertions.
\end{proof}

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
The result concerns genuine origin-symmetric decagons,
the untranslated linear distance and a sufficiently
small positive interval. It gives neither an effective
cutoff nor a theorem for arbitrary planar convex
bodies. The exact envelope is specified implicitly;
its higher coefficients are not computed here.
Finite diagnostics suggest a rescaled radius drift
\(t(h)-t_0\) of about \(120.4h\), or a physical
radius change of about \(120.4h^3\). This is a
non-interval observation, not an exact coefficient
or a cutoff estimate.

\paragraph{Research standard, status and verification.}
The governing protocol is the author's own published
\emph{AI Assisted Mathematical Research Public Release
Standard} (AIM-R), version 2.6, editorial edition 2
\cite{aimr}, with its organization and readability
companion \cite{guide}. The assertions remain
provisional analytic candidates. The index results
retain the stated predecessor inputs; the metric
argument is geometric. Exact algebra and finite
geometry checks supplement the written proof without
certifying its global or uniform arguments. The
companion Verification and Reproducibility Report
records the claim-to-premise map and remaining
assurance obligations.

\paragraph{AI assistance and actual human assessment.}
The author directed the investigation and retains
responsibility. Codex developed the proof, code and
manuscript. Claude (Anthropic) reviewed the proof component and Revision~1.
ChatGPT (OpenAI) reviewed the Version~1 proofs and exposition.
The companion report identifies the files and scope of each review. Qualified human mathematical
examination and formal proof verification are
undocumented, and the extent of the author's technical
examination is not established.

\paragraph{Tools and supporting material.}
Python exact arithmetic and high-precision numerical
diagnostics supplement the analytic argument; the
numerics are not interval certificates. The matching
\path{PLANAR_DECAGON_FINITE_EXTREMA_SUPPORT_V1_20261119.zip}
contains sources, checks, expected results, frozen
inputs and review evidence. Its report is
\path{report/PLANAR_DECAGON_FINITE_EXTREMA_VERIFICATION_REPORT_V1_20261119.pdf}.

\paragraph{Reuse and corrections.}
Original material is offered under CC0 1.0.
Included third-party material retains its own terms.
The author's corrections form is
\url{https://tally.so/r/XxVr7O}.

\end{document}